\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={The dissipation cost of approximating a reversible binary movie},pdfauthor={Mark Gladden},pdfsubject={Entropy production and finite hidden Markov models}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\TV}{TV}

\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Pois}{Poisson}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\osc}{osc}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\KL}{D}
\newcommand{\db}{d_{\mathrm{Ber}}}
\newcommand{\dpois}{d_{\mathrm P}}

\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\cM}{\mathcal M}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\title{The dissipation cost of approximating\\a reversible binary movie}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A stationary binary record can be invariant under time reversal while forcing dissipation in every compatible finite hidden Markov model. We construct such records for which each color's complete visit durations form an independent unit-exponential sequence, every prescribed collection of at most $2m$ complete visits has the independent exponential law, and an entire prescribed short movie agrees with an equilibrium telegraph. On an explicitly longer fixed window, however, the least stationary entropy production among all finite hidden continuous-time Markov models within total-variation error $\eps$ is $\Theta(\eps^{-1})$. No bound on hidden dimension, transition rates, or activity is imposed. One finite irreducible construction with bidirectional edges achieves this entropy order together with mean actual jump rate $O(\eps^{-1})$ and peak escape rate $O(\eps^{-2})$, preserving the exact exponential marginals and observed reversal. The entropy order also holds when only deterministic frames are compared at a sufficiently fine mesh proportional to $\eps^2$; necessity of that mesh is not established. Separately, the same physical finite witnesses can approach the short telegraph movie while their full-law robust minimum entropy costs diverge. The lower bound converts the scale information of a selected complete visit into a stationary entropy budget, including both boundary charges. The upper bound realizes only the selected prefix of a family of conditioned clocks. Analytic proofs and the exact scope of supplied Lean verification records are distinguished.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Formal-evidence scope: Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}]
\section{Introduction}\label{sec:intro}
Suppose a binary sensor produces a movie with no statistical arrow of time. Its complete visits to either label look like those of an equilibrium switch, even when arbitrarily separated visits of a prescribed finite order are examined. Can a hidden equilibrium machine, or a sequence of nearly equilibrium machines of increasing size, explain the record? The answer depends on which observations are required to agree and on the duration of the movie.

The distinction between a machine's dissipation and the minimum dissipation compatible with its observations is established in thermodynamic inference. Skinner and Dunkel formulate optimization over hidden realizations using partial transition and waiting-time data and exhibit time-symmetric observations with positive inferable entropy~\cite{skinner2021improved,skinner2021waiting}. Dobrynin and Stroujkova give a particularly close binary example: a reversible record with a hidden-dimension-independent positive entropy floor and an explicit finite upper realization~\cite{dobrynin2026}. Thus neither reversible-output dissipation nor optimization over hidden architectures is new here.

We study a different constraint: approximation of a fixed, higher-order binary path law on a fixed physical-time window. The target's unconditional waiting laws are exactly exponential. Each single-color sequence is iid, and every preassigned collection of at most $2m$ visits agrees with an equilibrium telegraph. Nevertheless a correlation among $2m+1$ selected visits creates a depleted timing interval followed by a populated one. The least entropy required to approximate that longer movie grows inversely with the allowed total-variation error. A prescribed shorter movie of the \emph{same target} remains exactly thermal.

Our lower bound uses the scale information of a transient selected passage. The first-passage and Fisher-information techniques of Pal, Reuveni, and Rahav~\cite{pal2021} and Shiraishi~\cite{shiraishi2021} are direct methodological predecessors. The additional work is to charge that selected transient experiment to the original stationary entropy, retain its entrance and exit terms, and remove any hidden peak-rate assumption. The matching construction conditions finite clocks on terminal marks while paying the actual jumps of only the required clock prefix. Exact exponential pooling and the stationary origin must survive this operation.

The observation model also matters. Transition-based waiting-time inference can reveal entropy through ratios of observed snippet probabilities~\cite{vandermeer2022}. Every visible trajectory/reverse divergence vanishes in our examples. Precision bounds for event counts and waiting times~\cite{pietzonka2024}, and optimal long-time estimation from sustained observations~\cite{prech2025}, address related clock resources but optimize different observables and limits. Here the observation horizon is fixed while the required accuracy tends to zero; all unconditional complete waiting-time variances remain one.

We state the exact hypotheses first, construct the target, prove the selected-visit budget and grid transfer, and then build the finite upper witnesses. A separate result concerns robust full-law minimum cost; it does not identify that quantity with a finite-window approximation cost. The earlier prediction-space optimization, reflection-positivity, and two-pole branches are recorded in the accompanying deferred-findings note, keeping the paper centered on the sharp approximation theorem.

\section{Models, observations, and main results}\label{sec:model}
\subsection{Physical model and three resources}
A competitor $M\in\cM$ consists of a finite state space, a time-independent row generator $Q$, a stationary probability row $\pi$, and a deterministic instantaneous label $\ell$ taking values in $\{A,B\}$. All microscopic states are even under physical time reversal. Reducibility and zero stationary masses are allowed; calculations may restrict to stationary support. Each individual model has finite rates, with no common cap across models. Time-dependent external protocols and sensors whose output depends on a past path are outside this class.

For $i\ne j$, put $F_{ij}=\pi_iq_{ij}$. In nats per unit time, define the extended entropy rate
\begin{equation}\label{eq:sigma}
\sigma(M)=\sum_{i<j}(F_{ij}-F_{ji})\log\frac{F_{ij}}{F_{ji}}.
\end{equation}
A pair of zero flows contributes zero; positive flow with zero reverse contributes $+\infty$. For finite cost the equivalent directed sum is $\sum_{i\ne j}F_{ij}\log(F_{ij}/F_{ji})$. The other resources are
\begin{equation}\label{eq:resources}
K(M)=\sum_i\pi_i\sum_{j\ne i}q_{ij},\qquad
\Lambda(M)=\max_{i:\pi_i>0}\sum_{j\ne i}q_{ij}.
\end{equation}
$K$ counts actual microscopic state changes. Extra ticks introduced by uniformization are not actual jumps. Interpreting \eqref{eq:sigma} as physical heat dissipation requires the usual thermodynamic realization assumptions; the theorem itself concerns stationary path entropy.

Let $P_M$ be the stationary observed path law. For a stationary binary c\`adl\`ag law $P$, write $P^W$ for its restriction to $[0,W]$, with the usual path Borel sigma field, and
\begin{equation}\label{eq:costs}
\begin{aligned}
d_W(M,P)&=\TV(P_M^W,P^W),\\
\cE_W(P,\eps)&=\inf_{M\in\cM:\ d_W(M,P)\le\eps}\sigma(M).
\end{aligned}
\end{equation}
Here $\TV(\mu,\nu)=\sup_E|\mu(E)-\nu(E)|$ and an empty infimum is $+\infty$. Define $\cK_W$ and $\cL_W$ by replacing $\sigma$ with $K$ and $\Lambda$. These are infima; attainment and leading constants are not asserted.

A complete visit is the full interval between consecutive visible crossings, with both endpoints identified. Crossing-Palm sampling places the origin at a typical counted crossing of a specified direction and indexes complete visits from it. It does not sample a visit in proportion to its length. The visit containing an arbitrary stationary physical time is length biased; its residual time is a different observation. All visit indices in the product-law statements below are fixed before examining the durations.

Observed reversibility means equality in law under ordinary reversal of the binary path, using the left-limit convention at jumps to retain a c\`adl\`ag path. It does not impose detailed balance on a hidden realization. Stationarity is required of every competitor; observed reversibility is a property of the constructed target and upper witnesses, not an extra lower-bound constraint.

\subsection{Fixed design}
Fix
\begin{equation}\label{eq:design}
\begin{gathered}
m\in\N,\quad m\ge1,\quad T_0>0,\quad a>T_0+\log(3/2),\\
0<u<v\le d_m:=-\log(1-2^{-m}),\qquad 0<z\le T_0,\\
w=\log2,\quad b=a+w,\quad L=mv+(m-1)z,\\
W=2L+u+b+w,\qquad W'=W-w/2.
\end{gathered}
\end{equation}
Time is fixed so that the reference telegraph switches at rate one. Constants below may depend on this whole design, including $m$, but never on the competitor or on $\eps$.

\begin{theorem}[Uncapped inverse-TV cost]\label{thm:main}
For every design \eqref{eq:design}, the explicitly constructed stationary binary law $P$ in Section~\ref{sec:target} is ergodic and invariant under time reversal. It has the following properties.

(i) Its entire $[0,T_0]$ path law equals that of the stationary unit-rate telegraph. At crossing-Palm sampling, both single-color sequences of complete durations are iid $\Exp(1)$. Every preassigned collection of at most $2m$ distinct complete visits has the product $\Exp(1)$ law. A specified collection of $2m+1$ visits does not.

(ii) There are positive constants $c_\sigma,C_\sigma,c_K,C_K,c_\Lambda,C_\Lambda,\eps_0$ such that, for $0<\eps\le\eps_0$,
\begin{equation}\label{eq:orders}
\begin{aligned}
\frac{c_\sigma}{\eps}\le\cE_W(P,\eps)&\le\frac{C_\sigma}{\eps},\\
\frac{c_K}{\eps}\le\cK_W(P,\eps)&\le\frac{C_K}{\eps},\\
\frac{c_\Lambda}{\eps^2}\le\cL_W(P,\eps)&\le\frac{C_\Lambda}{\eps^2}.
\end{aligned}
\end{equation}
The lower bounds range over all of $\cM$. A single finite irreducible model $M_\eps$ with bidirectional edges satisfies $d_W(M_\eps,P)\le\eps$ and all three displayed upper bounds simultaneously. Its observed law is exactly reversible. Both single-color Palm duration sequences are iid $\Exp(1)$, and every preassigned collection of at most $2m$ complete visits has the product law. The specified nonproduct marginal persists for sufficiently small $\eps$. Its color occupancies and directional crossing intensities are each $1/2$. Its short movie approximates the telegraph; exact short-movie equality in (i) belongs to the ideal target.
\end{theorem}

In particular $\cE_{T_0}(P,0)=0$, attained by the equilibrium telegraph. The theorem asserts a price on this specified longer $W$, not on every $W>T_0$. Prespecified visit indices may be far apart; adaptive selection of indices and arbitrary fixed-time frame laws are different observations. The first dependent marginal is counted by \emph{number of selected coordinates}; the witness spans $4m-1$ consecutive complete visits.

\subsection{Sufficient deterministic resolution}
Let $P^{W,h}$ be the law of the finite vector $(Y_0,Y_h,\ldots,Y_{\lfloor W/h\rfloor h})$, and let $\cE_{W,h}^{\rm grid}(P,\eps)$ be the infimum in \eqref{eq:costs} with distance only between these vectors.

\begin{theorem}[Deterministic-grid cost]\label{thm:grid}
For the same fixed design and target there is $c_{\rm grid}>0$ such that, with $h=c_{\rm grid}\eps^2$, for all sufficiently small positive $\eps$,
\begin{equation}\label{eq:gridorder}
\frac{c}{\eps}\le\cE_{W,h}^{\rm grid}(P,\eps)\le\frac{C}{\eps}.
\end{equation}
No continuous-movie closeness, hidden rate cap, or exact nuisance constraint is imposed on a grid competitor. The upper follows from the same $M_\eps$. The mesh is sufficient; no necessary resolution threshold is proved.
\end{theorem}

The grid lower bound is obtained from two predetermined bounded statistics of the frames after a known randomized playback operation (Section~\ref{sec:grid}). It does not extend the sharp $K$ or $\Lambda$ lower bounds to grid-only observation. The supplied formal endpoint has its own explicit sufficient mesh constant, recorded separately in Section~\ref{sec:formal}.

\section{An exponential record with a hidden timing edge}\label{sec:target}
\subsection{Indexed visits and symmetric parity}
At crossings, start with the alternating two-sided array
$\ldots,A_i,B_i,A_{i+1},B_{i+1},\ldots$.
The $A_i$ are iid $\Exp(1)$. Let $Z_{i,j}$, $1\le j\le m$, be the first $m$ binary digits of $1-e^{-A_i}$; conventions at dyadic endpoints affect a null set. All bits are independent and fair. Define
\begin{equation}\label{eq:parity}
D_i=\bigoplus_{j=1}^m(Z_{i-j+1,j}\oplus Z_{i+j,j}).
\end{equation}
Given the $A$ array, emit the $B_i$ independently with density $f_{D_i}$. Put
\begin{equation}\label{eq:densities}
\begin{aligned}
I&=(a,b],&J&=(b,b+w],\\
I_-&=(a-\log(3/2),a],\\
f_0(t)&=e^{-t}(1-\one_I(t)+\one_{I_-}(t)),\\
f_1(t)&=e^{-t}(1+\one_I(t)-\one_{I_-}(t)).
\end{aligned}
\end{equation}
The exponential masses of $I_-$ and $I$ both equal $e^{-a}/2$, so these are probability densities and $(f_0+f_1)/2=e^{-t}$. Each density and survival agrees with the unit exponential through $T_0$. The conditional means need not equal one. Figure~\ref{fig:densities} displays the cancellation and the retained edge.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{target_densities.pdf}
\caption{Exact target densities for $m=1$, $T_0=0.4$, and $a=\log4$. The two parity-conditioned $B$ densities pool to $e^{-t}$. The depleted interval $I$ of $f_0$ is followed by $J$, where $f_0=e^{-t}$. These are analytic target laws, not finite-device simulation data.}\label{fig:densities}
\end{figure}

For any nonempty finite set of rows in \eqref{eq:parity}, let $i_-$ and $i_+$ be its extreme indices. In column $j$, the bits at sites $i_--j+1$ and $i_++j$ survive their XOR. The resulting $2m$ sites are distinct. Revealing at most $2m-1$ entire $A$ variables leaves an unrevealed fair bit in every nonzero combination of the selected $D$ rows. Their conditional Fourier coefficients therefore vanish, so that vector of parity bits is uniform. Conditional emissions show that the entire $B$ sequence is iid exponential and independent of any fixed $2m-1$ $A$ visits. Together with the iid $A$ sequence this proves every stated product marginal of order at most $2m$. Finite-order independence constructions have a substantial prior literature~\cite{bradley2009}; the role of this stencil is to place the dependence in a reflected duration gate.

Let $E$ require that the left and right parity halves around $B_0$ are both even. Each half uses digit $j$ of its $j$th outward $A$ visit. Then $\PP_{\rm Palm}(E)=1/4$, $E$ forces $D_0=0$, and
\begin{equation}\label{eq:paritybins}
x:=\PP_{\rm Palm}(E,B_0\in I)=0,\qquad
y:=\PP_{\rm Palm}(E,B_0\in J)=\frac{e^{-a}}{16}.
\end{equation}
Thus the $2m$ neighboring $A$ visits together with $B_0$ are not mutually independent. Intermediate $B$ visits only enlarge the complete tape to $4m-1$ coordinates.

\subsection{Physical-time stationarity and the short movie}
Stationarize by Palm inversion: integrate the origin through a typical pair of length $A_0+B_0$, divide by its mean $2$, and use the uniform interior location. This produces directional crossing rates $1/2$, color probabilities $1/2$, and a nonexplosive stationary path. The indexed array is a factor of iid words and emission uniforms and is ergodic; its suspension is ergodic. Reflection exchanges the two halves of \eqref{eq:parity}, preserves all indexed duration laws, and reverses the uniform age in the length-biased starting visit. Hence the physical-time observed law is reversible.

To identify its $T_0$-movie, condition on the $A$ array. Any $B$ visit that starts inside the movie contributes either $f_{D_i}(t)$ or its survival at a time $t\le T_0$; both contributions are parity independent and exponential. If the origin lies in $B$ and the first exit is at residual time $s\le T_0$, integration over the starting age gives the \emph{unnormalized} survival $e^{-s}$, again independent of the surrounding $A$ variables. The event of staying in the initial $B$ throughout the window has probability
\begin{equation}\label{eq:noexit}
\tfrac12\E(B_0-T_0)_+=\tfrac12e^{-T_0}.
\end{equation}
The $A$ terms are already exponential. Eliminating these factors on every finite jump simplex, together with the no-jump atoms, gives the full telegraph path law. Resampling an unbiased word after size-biasing the initial duration would give an incorrect argument.

\subsection{A bounded long-window observation}\label{sec:guard}
Use a smaller, bounded flank event for the quantitative theorem. On either outward flank require its $m$ $A$ durations in $(u,v)$ and its $m-1$ intervening $B$ durations in $(0,z)$. Call the past and future events $G$ and $H$. The chosen $A$ words are all zero, while each short $B$ contributes a parity-independent factor. With
\begin{equation}\label{eq:gateconstants}
\begin{aligned}
\theta&=(e^{-u}-e^{-v})^{2m}(1-e^{-z})^{2m-2},\\
\gamma&=\tfrac12\theta e^{-b-w}>0,
\end{aligned}
\end{equation}
the target joint \emph{intensity} density of selected central durations is
\begin{equation}\label{eq:edge}
f_P(t)=\tfrac12\theta f_0(t),\qquad
f_P|_I=0,\quad f_P(t)\ge\gamma\quad(t\in J).
\end{equation}
For any competitor, qualifying $G$ entrances are separated by more than $u$: each has its own immediately preceding complete $A$ visit of length greater than $u$. Thus at most one qualifying central entrance lies in an anchor interval of length $u$. Its intensity $\rho$ obeys $\rho\le1/u$, even if unqualified crossings occur arbitrarily rapidly.

Count centers in $(L,L+u]$. Every flank has length at most $L$. A central duration in a subset $B_*\subset I\cup J$ is therefore decided within $[0,W]$, rejecting incomplete required visits. If $f$ denotes the competitor's joint $G,H$ duration intensity, stationarity gives the bounded event probability
\begin{equation}\label{eq:guardprob}
\PP(\hbox{qualifying center with duration in }B_*)
=u\int_{B_*}f(t)\,dt.
\end{equation}
Consequently movie TV error $\eps$ bounds each such intensity error by $\eps/u$. This uses a Bernoulli event, not an unbounded count or convergence of raw Palm laws. For bins $(b-s,b]$ and $(b,b+s]$ with $s\le w/2$, all needed observations fit within $W'=W-w/2$.

\section{From selected passage information to entropy}\label{sec:budget}
The central estimate applies to every finite competitor, without its having the target's reversal or exponential marginals. It first includes a peak-rate term; Section~\ref{sec:grid} removes that term by an entropy-contracted proxy.

\begin{lemma}[Selected-visit scale information]\label{lem:fisher}
Let $M$ have finite entropy and peak rate $\Lambda$. Select complete $B$ visits by the past gate $G$ of Section~\ref{sec:guard}, at intensity $\rho>0$, and accept their future with $H$. Both gates inspect only exterior complete visits. Let $f(t)$ be the unnormalized joint $G,H$ duration intensity. If $f$ has positive mass, then
\begin{equation}\label{eq:fisher}
\mathcal I(f):=\int_0^\infty\frac{(f(t)+tf'(t))^2}{f(t)}\,dt
\le\frac{\sigma}{2}+\rho\left[\frac32+\log\frac{\Lambda}{\rho}\right].
\end{equation}
The spacing guard gives $\rho\le1/u$. A zero accepted mass makes the later separation tests vacuous. Positive mass implies $f(t)>0$ for every $t>0$: one successful reachable itinerary has a positive holding-time density throughout $(0,\infty)$. This also justifies the divisions and square-root derivative below.
\end{lemma}

\subsection{The entrance and exit are part of the experiment}
Remove zero stationary states and restrict visit calculations to crossing-active closed classes, without renormalizing $\pi$. Trapped single-color classes contribute only nonnegative additional entropy. Let $\mu$ be the finite intensity measure of a complete $B$ excursion, including its entering $A\to B$ edge, internal path and holding times, and exiting $B\to A$ edge. Its reverse $\mu^*$ has equal mass. Holding factors cancel under reversal, and the log density ratio is the sum of
\begin{equation}\label{eq:flowratio}
\log R_{ij},\qquad R_{ij}=\frac{\pi_iq_{ij}}{\pi_jq_{ji}},
\end{equation}
over every traversed edge, including both boundary edges. Stationary excursion occupation therefore gives
\begin{equation}\label{eq:excursionbudget}
\int\log\frac{d\mu}{d\mu^*}\,d\mu
=\sigma_{B,\mathrm{act}}+\sigma_X\le\sigma.
\end{equation}
$\sigma_X$ counts the cross-color unordered edge contributions in \eqref{eq:sigma}; both directed crossing flows occur in the excursion integral.

By the Markov property the past gate thins an entering edge $a\to i$ with probability $s_{ai}\in[0,1]$. Write $U,V$ for densities of $\mu,\mu^*$, and $s$ for this edge-measurable thinning. Selection need not decrease the signed log-ratio integral. The pointwise inequality
\begin{equation}\label{eq:thinningpoint}
(1-s)U\log(U/V)\ge(1-s)(U-V)
\end{equation}
and equality of total masses imply the correct bound
\begin{equation}\label{eq:thinning}
L_s:=\int sU\log(U/V)\le\sigma+\rho,
\qquad \rho=\int sU.
\end{equation}
The additional selected intensity cannot in general be omitted.

For $i\in B$ define the true and reversed exit rates
\begin{equation}\label{eq:entrydata}
\begin{aligned}
e_i&=\sum_{d\in A}q_{id},&\bar e_i&=\frac{\sum_{a\in A}\pi_aq_{ai}}{\pi_i},\\
\beta_i&=\sum_{a\in A}s_{ai}\pi_aq_{ai},&p(t)&=\beta e^{tQ_{BB}},\\
j_i(t)&=p_i(t)e_i,&\Gamma_i&=\int_0^\infty j_i(t)\,dt.
\end{aligned}
\end{equation}
Here $\sum\beta_i=\sum\Gamma_i=\rho$, and both $e_i$ and $\bar e_i$ are at most $\Lambda$, the latter by stationary flow balance. Denote selected expected log-flow sums on entry, internal edges, and exit by $A_0,B_0,A_1$. Entry log-sum, after reducing the numerator by $s_{ai}$, and exit log-sum give
\begin{equation}\label{eq:endpoints}
\begin{aligned}
A_0&\ge\sum_i\beta_i\log\frac{\beta_i}{\pi_i e_i},\\
A_1&\ge\sum_i\Gamma_i\log\frac{e_i}{\bar e_i},\qquad
A_0+B_0+A_1=L_s.
\end{aligned}
\end{equation}
Only supported positive fluxes require a logarithm; other terms vanish.

\subsection{Transient entropy charged to the stationary budget}
The transient internal entropy is
\begin{equation}\label{eq:transient}
S=\int_0^\infty\sum_{i<j\in B}(x_{ij}-x_{ji})
\log\frac{x_{ij}}{x_{ji}}\,dt,\qquad x_{ij}=p_i(t)q_{ij}.
\end{equation}
Differentiate $\sum_i p_i\log(p_i/\pi_i)$ under the killed forward equation, integrate, and use decay of the surviving mass. This yields
\begin{equation}\label{eq:potentialidentity}
S=B_0+\sum_i\beta_i\log\frac{\beta_i}{\pi_i}
-\int_0^\infty\sum_i j_i\log\frac{p_i}{\pi_i}\,dt-\rho.
\end{equation}
Initial zero coordinates are handled by $x\log x\to0$; the finite crossing components are transient, so the terminal boundary term vanishes. Substituting \eqref{eq:endpoints} and $j_i=p_ie_i$ gives
\begin{equation}\label{eq:twologs}
\begin{split}
S\le L_s+\sum_i\beta_i\log e_i+\sum_i\Gamma_i\log\bar e_i\\
-\int_0^\infty\sum_i j_i\log\frac{j_i}{\pi_i}\,dt-\rho.
\end{split}
\end{equation}
Both endpoint logs have a plus sign.

The normalized joint law $j_i(t)/\rho$ of exit age and pre-exit state has mean age $\tau\le1/\rho$: selected complete visits occupy disjoint physical time. Relative entropy against an exponential of mean $\tau$, independently marked by $\pi_i/\pi(B)$, gives
\begin{equation}\label{eq:exitentropy}
-\int\sum_i j_i\log(j_i/\pi_i)
\le\rho\left[1+\log\frac{\pi(B)\tau}{\rho}\right].
\end{equation}
Combining \eqref{eq:thinning}, \eqref{eq:twologs}, and \eqref{eq:exitentropy},
\begin{equation}\label{eq:Sbound}
S\le\sigma+\rho\left[1+2\log\frac{\Lambda}{\rho}\right].
\end{equation}
This charges selected intensity, not raw crossing traffic or a smallest stationary mass.

\subsection{An auxiliary scale perturbation}
The future gate is a fixed acceptance probability $h_{id}$ given the exit edge. Thus
$f(t)=\sum_{i\in B,d\in A}p_i(t)q_{id}h_{id}$.
For $c$ near one, put $x_c=p_i(ct)q_{ij}$ and $y_c=p_j(ct)q_{ji}$, and change the internal rate to
\begin{equation}\label{eq:tilt}
q^{(c)}_{ij}(t)=q_{ij}\left[1+(c-1)\frac{x_c-y_c}{x_c+y_c}\right],
\end{equation}
with zero fraction when both terms vanish; multiply every exit rate by $c$. Pair net currents on the row $p(ct)$ are multiplied by $c$, so this row solves the new killed equation. The accepted density becomes $cf(ct)$ with unchanged total accepted mass. This age-dependent process is an auxiliary statistical experiment, not an allowed physical implementation.

The path Fisher cost is
\begin{equation}\label{eq:pseudoentropy}
\rho+\int_0^\infty\sum_{i<j\in B}\frac{(x_{ij}-x_{ji})^2}{x_{ij}+x_{ji}}\,dt
\le\rho+S/2.
\end{equation}
Indeed the path divergence, base relative to perturbed, contains
$p_iq_{ij}[-\log(1+d)+d]$ for each fractional rate change $d$. Divide by $(c-1)^2/2$ and use bounded fractional changes and finite expected jumps. The scalar inequality $(x-y)\log(x/y)\ge2(x-y)^2/(x+y)$ gives the last bound. Projection to successful duration and one rejected-event atom contracts divergence. The compensated scalar KL integrand is nonnegative; Fatou then gives $\mathcal I(f)\le\rho+S/2$, proving \eqref{eq:fisher}.

The transient entropy-plus-exit mechanism appears in Pal, Reuveni, and Rahav~\cite{pal2021}, Eqs.~(8)--(11) of their preprint. The fractional current tilt and pseudoentropy comparison in \eqref{eq:tilt}--\eqref{eq:pseudoentropy} use the mechanism of Shiraishi~\cite{shiraishi2021}, Eqs.~(24)--(26). Here the additional step is \eqref{eq:Sbound} for an entrance-selected passage of the original stationary machine, followed by the uncapped transfer below. A selector that directly inspects and truncates the central duration would invalidate the scaling argument.

\subsection{Information forced by an edge}
For $0<s\le\min(b/2,w/2)$, suppose the early and late \emph{event probabilities} of \eqref{eq:guardprob} are at most $X$ and at least $Y$, respectively. There are $t_-\in[b-s,b]$ and $t_+\in[b,b+s]$ with
$f(t_-)\le X/(us)$ and $f(t_+)\ge Y/(us)$.
If $Y>X$, Cauchy--Schwarz applied to
\begin{equation}\label{eq:sqrtderivative}
\frac{d}{dt}\sqrt{tf(t)}=\frac{f(t)+tf'(t)}{2\sqrt{tf(t)}}
\end{equation}
gives
\begin{equation}\label{eq:edgeinformation}
\mathcal I(f)\ge\frac{2b(b-s)}{us^2}
\pos{\sqrt Y-\sqrt X}^{2}.
\end{equation}
The interval length is at most $2s$, $t\ge b-s$, and $t_+\ge b\ge t_-$. A strip of width $s$ across the target edge has late mass of order $s$ and early mass zero, so \eqref{eq:edgeinformation} is of order $s^{-1}$. Direct use of \eqref{eq:fisher} still subtracts a log peak. Arbitrarily large peaks require the following separate transfer.

\section{Uncapped inference from deterministic frames}\label{sec:grid}
\subsection{An entropy-contracted comparison generator}
For an arbitrary finite stationary competitor and $h>0$, set
\begin{equation}\label{eq:proxy}
Q_h=\frac{e^{hQ}-I}{h}.
\end{equation}
It has stationary row $\pi$ and peak at most $1/h$. If $F^{(h)}_{ij}=\pi_i(e^{hQ})_{ij}$, then
\begin{equation}\label{eq:proxyentropy}
\sigma(Q_h)=\frac{\KL(F^{(h)}\Vert(F^{(h)})^{\mathsf T})}{h}
\le\sigma(Q).
\end{equation}
The inequality is stationary hidden-path to endpoint data processing. It uses no observed irreversibility. A deterministic skeleton of $Q$ read at independent rate-$1/h$ Poisson ticks has exactly the law of $Q_h$. This is Poisson playback of a fixed grid skeleton, not observation of $Q$ at Poisson times.

\subsection{Two bounded statistics of a finite frame vector}
Record $Y_0,Y_h,\ldots,Y_{nh}$ with $n=\lfloor W/h\rfloor$. Independently draw a Poisson clock on $[0,W']$. If its count exceeds $n$, return no success. Otherwise hold frame $j$ between playback ticks $j$ and $j+1$ and apply the guarded early/late tests from Section~\ref{sec:guard}. Reject incomplete boundary visits. Let $x,y$ be the resulting early and late success probabilities under a data grid law, and put
\begin{equation}\label{eq:overflow}
q_h=\PP\{\Pois(W'/h)>\lfloor W/h\rfloor\}.
\end{equation}
The operation is a specified Markov kernel on a finite vector and uses no competitor data beyond $W$.

\begin{proposition}[Finite-grid entropy certificate]\label{prop:gridcertificate}
Suppose $0<h\le\min(1,u)$ and $0<s\le\min(b/2,w/2)$. A finite stationary competitor whose grid law is within TV $\tau$ of the data law satisfies
\begin{equation}\label{eq:gridcertificate}
\begin{split}
\sigma\ge\max\left\{0,\ \frac{4b(b-s)}{us^2}
\pos{\sqrt Y-\sqrt X}^{2}\right.\\
\left.\hspace{1.8em}-\frac2u\left[\frac32+\log\frac{u}{h}\right]\right\},
\end{split}
\end{equation}
where $Y=(y-\tau)_+$ and $X=\min(1,x+\tau+q_h)$.
\end{proposition}
\begin{proof}
The clipped competitor statistics differ from $x,y$ by at most $\tau$. Clipping can only remove a success. Thus the untruncated proxy has early success at most $X$ and late success at least $Y$. Apply \eqref{eq:edgeinformation} and \eqref{eq:fisher} to that proxy. For $\rho\le1/u$ and $h\le u$, the function
$\rho[3/2+\log(1/(h\rho))]$ increases up to $1/u$.
Use \eqref{eq:proxyentropy} and double \eqref{eq:fisher}. Infinite-cost competitors satisfy the inequality trivially.
\end{proof}

The inequality also applies if only the two particular statistics have model error at most $\tau$. Those errors do not conversely establish global grid TV.

\subsection{Target event stability and the quadratic mesh}
Let $N_t$ be the independent playback count and
\begin{equation}\label{eq:clockdeviation}
D_h=h+\sup_{t\le W'}|hN_t-t|,\qquad
\E D_h\le h+2\sqrt{W'h}.
\end{equation}
The last inequality is the $L^2$ Doob maximal bound for the compensated Poisson martingale. Condition on the clock. If $D_h\ge(W-W')/8$, use the trivial probability bound one. Otherwise discard target configurations with a crossing within $4D_h$ of any endpoint in $\{0,L,L+u,W'\}$, or a complete visit starting in $[0,W]$ whose duration is within $6D_h$ of any of
\begin{equation}\label{eq:boundarylist}
0,\ u,\ v,\ z,\ b-s,\ b,\ b+s.
\end{equation}
The target's total crossing intensity is one and both marginal duration densities are $e^{-t}\le1$. Campbell's formula bounds these exclusions by $32D_h+84WD_h$. The zero-duration boundary rules out a missed pair of jumps in one cell. The deterministic endpoint exclusions protect partial visits and the terminal observation margin. Off this exceptional set, every relevant crossing is represented once, is displaced by at most $D_h$, and retains all gate and bin memberships; clipping cannot occur.

Consequently each target event probability changes by at most
\begin{equation}\label{eq:griderror}
C_0(h+2\sqrt{W'h}),\qquad
C_0=32+84W+\frac8{W-W'}.
\end{equation}
The same upper bound suffices for $q_h$. This comparison is uniform in the moving bin width $s$ because only the fixed number of boundaries matters. It is a comparison of event probabilities, not a TV coupling of entire retimed continuous paths.

Set $g=u\gamma s$ and choose
\begin{equation}\label{eq:analyticmesh}
h=\min\left\{1,u,
\left[\frac{g}{64C_0(1+2\sqrt{W'})}\right]^2\right\}.
\end{equation}
Then the target's clipped early probability is at most $g/64$, its late probability at least $63g/64$, and $q_h\le g/64$. If a competitor's grid error is $\eps\le g/64$, Proposition~\ref{prop:gridcertificate} yields
\begin{equation}\label{eq:inversebound}
\sigma\ge\frac{c_1}{s}-c_2[1+\log(1/s)]
\ge\frac{c_3}{s}
\end{equation}
for sufficiently small $s$. Take $s=64\eps/(u\gamma)$, so $g=64\eps$. For small $\eps$, \eqref{eq:analyticmesh} is $h=c_{\rm grid}\eps^2$ with
\begin{equation}\label{eq:cgrid}
c_{\rm grid}=[C_0(1+2\sqrt{W'})]^{-2}>0.
\end{equation}
This proves the grid lower bound in Theorem~\ref{thm:grid}; projection gives the uncapped movie lower bound in Theorem~\ref{thm:main}. The upper construction below closes both orders.

The prescribed mesh shrinks with tolerance. The argument establishes neither the coarsest usable mesh nor a divergence at fixed instrument resolution. The optional independent-record confidence calculation in Appendix~\ref{app:statistics} controls the two statistics, not whole-law distance.

\section{A finite construction with matching orders}\label{sec:upper}
We now construct $M_\eps$ with exact nuisance laws. Approximation by correlated phase-type laws is established territory~\cite{buchholz2021}, as is preferential refinement near thresholds in multilevel estimation~\cite{hajiali2022}. The resource issue here is to preserve exact pooling while paying the actual jumps and stationary entropy of only the selected physical prefix.

\subsection{Conditional emission families}
Both colors can be written using a finite piecewise constant probability row $g(t)=(g_j(t))$, with finitely many positive thresholds $\mathcal D$, constant beyond the last threshold. Put
\begin{equation}\label{eq:idealmarks}
p_j=\int_0^\infty e^{-t}g_j(t)\,dt>0,
\qquad f_j^*(t)=e^{-t}g_j(t)/p_j.
\end{equation}
For $A$, the mark is its $m$-bit word, $p_j=2^{-m}$ and $g_j$ is the indicator of the corresponding quantile interval. For $B$, take $g_j=f_j/(2e^{-t})$, $j=0,1$, and $p_j=1/2$. The symbol $f_j$ in this last expression refers to \eqref{eq:densities}. Extend the rows constantly to negative times when reading auxiliary signed clocks.

We will obtain finite conditional densities $f_{j,\eta}$ such that, for a small dyadic $\eta$,
\begin{equation}\label{eq:weightedapprox}
\begin{aligned}
\sum_jp_jf_{j,\eta}(t)&=e^{-t}\quad\hbox{for all }t>0,\\
\int_0^\infty(1+t)|f_{j,\eta}-f_j^*|\,dt&\le C\eta.
\end{aligned}
\end{equation}
The weight $t$ is needed for a stationary movie's initial length-biased visit.

\subsection{A terminal partition of virtual clock readings}
Write $\eta=2^{-J}$, $\delta_l=2^{-l}$, $n_l=\delta_l^{-2}$ for $0\le l\le J$, and
\begin{equation}\label{eq:clockscales}
a_l=\delta_l(\delta_l/\eta)^{1/2},\quad
\vartheta=\eta^4,\quad
B=\lceil\eta^{-4}\rceil+\lceil\max\mathcal D\rceil+4.
\end{equation}
An empty threshold set uses just an ordinary exponential. Otherwise coordinate $l$ is a cyclic walk on the integers $-Bn_l,\ldots,Bn_l$, with forward rate $2n_l$ and backward rate $n_l$, including the seam. Its initial row is $(1-\vartheta)\delta_0+\vartheta\,\mathrm{Uniform}$. All coordinates are independent conditional on one independent killing age $T\sim\Exp(1)$.

In this \emph{virtual} experiment inspect coordinate $l$, divided by $n_l$, at the common kill. Before $J$, continue if the reading is within $a_l$ of a threshold, otherwise stop; always stop at $J$. Smooth each nonterminal continuation probability to $(1-\vartheta)c_l+\vartheta/2$ and each mark row to $(1-\vartheta)g+\vartheta p$. Reuse $c_l$ for the smoothed probabilities, keeping $c_J=0$. Let $v_{lj}$ be the resulting mark probability at level $l$ and set
\begin{equation}\label{eq:terminalpartition}
b_{lj}(x_0,\ldots,x_l)
=\left[\prod_{i<l}c_i(x_i)\right](1-c_l(x_l))v_{lj}(x_l).
\end{equation}
These positive terminal weights sum to one over $l,j$ at every complete vector of readings. With $H_l$ the prefix product generator and $\alpha_l$ its product start, the subdensities
\begin{equation}\label{eq:subdensity}
d_{lj}(t)=e^{-t}\alpha_l e^{tH_l}b_{lj}
\end{equation}
therefore sum \emph{identically} to $e^{-t}$. This follows from consistent prefix projections and the pointwise partition, not from matching finitely many moments.

\subsection{Accuracy and the work of reached prefixes}
For an unwrapped clean coordinate,
$X_l(t)=\Pois(2n_lt)-\Pois(n_lt)$ has mean $n_lt$ and centered fourth moment
\begin{equation}\label{eq:fourthmoment}
\E(X_l(t)-n_lt)^4=27n_l^2t^2+3n_lt.
\end{equation}
An early wrong stop relative to a threshold $d$ requires
$|X_l(t)/n_l-t|\ge|t-d|+a_l$.
Integrating the fourth-moment bound against $(1+t)e^{-t}dt$ bounds this error by $C\delta_l^4/a_l^3$. At the forced final level, first discard $|t-d|\le\delta_J$, then integrate the same bound outside; the error is $O(\eta)$. Summing the early errors gives
\begin{equation}\label{eq:errorsum}
\sum_{l<J}\frac{\delta_l^4}{a_l^3}
=\eta^{3/2}\sum_{l<J}\delta_l^{-1/2}=O(\eta).
\end{equation}
From a clean start, any seam crossing by time $t$ requires at least $Bn_l$ attempts, so its probability is at most $3t/B$. Bad starts and smoothing contribute $O(\vartheta)$ per level. Their length-weighted integrated total is $O((J+1)(B^{-1}+\vartheta))=o(\eta)$. Thus the entire marked approximation has weighted $L^1$ error $O(\eta)$, including its infinite time tail.

For work, the free biased walk has expected total occupation time at each site at most $1/n_l$. Conditional on reaching that site, its return probability after departure is $2/3$ and its mean holding time is $1/(3n_l)$. Hence integration against the bounded weight $te^{-t}$ assigns a reading band of radius $a$ mass at most $C(a+1/n_l)$. If $L_*$ is the stopping level,
\begin{equation}\label{eq:reach}
\E[T\one_{\{L_*\ge i\}}]
\le C(a_{i-1}+n_{i-1}^{-1}+\vartheta+B^{-1}).
\end{equation}
Conditional on $T=t$, \emph{reaching} level $i$ depends only on earlier coordinates and decision coins. It is independent of coordinate $i$'s path. Stopping at $i$ does not have this independence. If $N_i(t)$ counts its actual jumps, then
\begin{equation}\label{eq:work}
\begin{split}
\E\left[1+\sum_{i\le L_*}N_i(T)\right]
=1+3\sum_i n_i\E[T\one_{\{L_*\ge i\}}]\\
\le C\left[1+\sum_{i=1}^J n_i a_{i-1}
+(\vartheta+B^{-1})\sum_i n_i\right]
=O(\eta^{-1}).
\end{split}
\end{equation}
The leading one counts the genuine color exit. All earlier counters in a reached prefix are charged. Running every virtual coordinate on every path would have a different cost.

\subsection{Realizing a terminal branch before entry}
Let $q_j=\sum_l\int d_{lj}$. It differs from $p_j$ by $O(\eta)$. A maximal categorical coupling sends $q$ to $p$, retaining the diagonal except for surplus mass. Since $\min_jp_j>0$ is fixed, every raw category changes with probability $O(\eta)$. Apply this same stochastic matrix to all terminal mark rows. It preserves their row sums, the pooled density, and the stopping-level law. The additional weighted error is $O(\eta)$. Each corrected row remains at least $\vartheta\min_jp_j/2$ entrywise for small $\eta$.

For a corrected branch $(l,j)$ set
\begin{equation}\label{eq:doob}
\begin{aligned}
R_l&=(I-H_l)^{-1},&h_{lj}&=R_lb_{lj},&w_{lj}&=\alpha_lh_{lj},\\
S_{lj}&=D_{lj}^{-1}(H_l-I)D_{lj},&D_{lj}&=\diag(h_{lj}).
\end{aligned}
\end{equation}
Given mark $j$, choose level $l$ at entry with probability $w_{lj}/p_j$, start its phase at row $\alpha_lD_{lj}/w_{lj}$, evolve with killed generator $S_{lj}$, and exit with column $b_{lj}/h_{lj}$. The joint level/phase entry probability is $\alpha_l(x)h_{lj}(x)/p_j$. Multiplying internal $h$ ratios along a path and the final exit factor proves that this is exactly conditioning the prefix path on its terminal weight. It gives density $d_{lj}/w_{lj}$, so \eqref{eq:weightedapprox} follows.

This implementation does not know a future duration. Fixed entry probabilities and a finite time-independent generator produce that conditional path law. It has only the selected prefix coordinates. In particular
\begin{equation}\label{eq:countidentity}
w_{lj}\E[N\mid l,j]=\alpha_lR_l\diag(h_{lj})\lambda_l,
\end{equation}
where $\lambda_l$ is the prefix total departure column including exit. Averaging recovers the projected work in \eqref{eq:work}. Similarity leaves the diagonal unchanged, giving
\begin{equation}\label{eq:peakupper}
\lambda_l=1+3\sum_{i\le l}n_i\le C\eta^{-2}.
\end{equation}
Starts and exits are strictly positive; internal edges have both directions.

\subsection{Word memory, exact marginals, and a stationary movie}
During pair $A_i,B_i$ store
$\mathsf W_i=(Z_{i-m+1},\ldots,Z_{i+m})$,
which determines both active marks. At $A\to B$ keep the register; at $B\to A$ shift and append an independent uniform word. Each kernel preserves the uniform register law $\nu$. At every boundary, independently with probability $\eta$, replace the usual update by an independent fresh $\nu$ register. Start the new color's conditional level and phase with its positive entry row. A cross-label rate is
\begin{equation}\label{eq:crossrate}
e(x)[(1-\eta)K_c(\mathsf W,\mathsf W')+\eta\nu(\mathsf W')]
\alpha^{\rm entry}_{j'}(x').
\end{equation}
It is positive for every pair of eligible cross-color states. The full finite chain is irreducible and has bidirectional support; its total escape is still the phase diagonal in \eqref{eq:peakupper}.

At crossing-Palm times the register is uniform. Private emission randomness is independent across visits conditional on the words. The XOR argument in Section~\ref{sec:target} works after revealing a whole $A$ word, which is more informative than its noisy emitted duration. Conditional on the iid cut positions, independent uncut segments start with the correct uniform register for either color. Product marginals within each segment, and then independence across segments, give all required low-order and single-color identities after mixing over cuts. Equation~\eqref{eq:weightedapprox} makes each marginal \emph{exactly} exponential. Reflection reverses the symmetric stencil and the iid cut pattern; suspension by length and uniform age gives exactly reversible observed physical-time laws. This does not imply microscopic detailed balance.

Mean holds one give both directional crossing rates and both color occupations $1/2$. At the stationary origin, couple the \emph{joint} register and full duration with its ideal counterpart after weighting by duration, then use a shared uniform interior age. Equation~\eqref{eq:weightedapprox} bounds initial failure by $C\eta$. At each subsequent reached entrance, while the environments agree, emission coupling and a possible cut cost at most $C\eta$, uniformly over the mark. The common surviving sublaw is dominated by the ideal law. The latter has mean $W$ subsequent entrances before time $W$, so the expected number charged under the surviving sublaw is at most $W$. Therefore
\begin{equation}\label{eq:movieupper}
\TV(P_{M_\eta}^W,P^W)\le C_W\eta,
\qquad K(M_\eta)\le C\eta^{-1}.
\end{equation}
This includes initial and terminal censoring and does not truncate visits at an artificial fixed count. The same argument applies to every fixed finite window.

\subsection{Entropy without an extra logarithm}
At stationarity the $\log\pi$ potentials cancel in the complete directed rate sum, so $\sigma=\sum_{x\ne y}\pi_xq_{xy}\log(q_{xy}/q_{yx})$. Within a conditioned prefix an edge log ratio is
\begin{equation}\label{eq:affinity}
\log(q_{xy}/q_{yx})=\pm\log2+2(\log h(y)-\log h(x)).
\end{equation}
The first term costs at most $(\log2)K$ in absolute expectation. The second telescopes over a \emph{complete visit}; it is not paid separately at every internal jump.

Every $b_{lj}$ is bounded below by a fixed constant times $(\vartheta/2)^{J+2}$. Since $R_l$ is stochastic, the same bound holds for $h_{lj}$, while $h_{lj}\le1$. Thus $\osc\log h=O((1+\log(1/\eta))^2)$. Moreover
\begin{equation}\label{eq:startlower}
\alpha_l(x)\ge\left[\frac{\vartheta}{2Bn_J+1}\right]^{J+1}.
\end{equation}
Together with \eqref{eq:crossrate}, the positive exit and refresh terms give lower cross rates $\exp[-C(1+\log(1/\eta))^2]$ and upper rates $C\eta^{-2}$. Their total stationary crossing intensity is exactly one. The accumulated internal potential and boundary costs are consequently $O(\log^2(1/\eta))$ per unit time, and
\begin{equation}\label{eq:entropyupper}
\sigma(M_\eta)\le (\log2)K(M_\eta)
+C(1+\log(1/\eta))^2\le C'\eta^{-1}.
\end{equation}
Choose dyadic $\eta$ comparable to $\eps/C_W$. Equations~\eqref{eq:peakupper}, \eqref{eq:movieupper}, and \eqref{eq:entropyupper} prove the simultaneous upper bounds. Appendix~\ref{app:kinetic} gives the inherited all-competitor kinetic lower bounds. The number of product states can be very large; no state efficiency or optimum leading coefficient follows.

\section{Finite witnesses and robust full-law cost}\label{sec:robust}
The finite-window costs above optimize approximate agreement with the ideal target. We now use a different functional on a complete stationary observed law $R$:
\begin{equation}\label{eq:robustdefinitions}
\begin{aligned}
V_{\rm ex}(R)&=\inf_{M:\ P_M=R}\sigma(M),\\
V_{\rm rob}(R)&=\inf_{(M_n):\ P_{M_n}\Rightarrow R}\liminf_n\sigma(M_n).
\end{aligned}
\end{equation}
Here whole laws are Borel probability measures on the two-sided binary path space $D(\R,\{A,B\})$. The convergence is weak convergence for its local Skorokhod $J_1$ topology. Hidden dimensions and rates may vary. The infimum of an empty family is infinite. A constant exact sequence gives $V_{\rm rob}\le V_{\rm ex}$, without asserting equality or attainment. For $V_{\rm rob}(P_j)$ the tier $j$ is fixed while the approximating index $n$ tends to infinity; only afterwards is $j$ increased.

\begin{theorem}[One finite physical family with diverging required cost]\label{thm:finitewitness}
For each fixed $m\ge1$ and $a>\log(3/2)$ there is a sequence of finite irreducible CTMCs with bidirectional edges, stationary observed laws $P_j$, and finite individual entropy rates, with all the exact low-order and single-color Palm marginal properties of Theorem~\ref{thm:main}. Their observed laws are exactly reversible. For every fixed $0\le T\le a-\log(3/2)$,
\begin{equation}\label{eq:shortlimit}
\TV(P_j^T,P_{\rm tel}^T)\longrightarrow0.
\end{equation}
For those same physical models, let $E_{\rm phys}$ apply the two outward parity selectors of Section~\ref{sec:target} to the first $m$ binary digits of $1-e^{-A_i}$ computed from their actual complete $A$ durations. Define the joint Palm masses
\begin{equation}\label{eq:finitemasses}
\begin{aligned}
x_j&=\PP_{{\rm Palm},j}(E_{\rm phys},B_0\in I)\longrightarrow0,\\
y_j&=\PP_{{\rm Palm},j}(E_{\rm phys},B_0\in J)\longrightarrow e^{-a}/16.
\end{aligned}
\end{equation}
The gate does not substitute the machine's latent register bits for the observed durations. Moreover,
\begin{equation}\label{eq:finitecosts}
V_{\rm rob}(P_j)\le V_{\rm ex}(P_j)<\infty,
\qquad V_{\rm rob}(P_j)\longrightarrow\infty.
\end{equation}
Thus for every finite budget and every positive short-movie tolerance, one sufficiently large finite tier satisfies both requirements simultaneously.
\end{theorem}

The robust divergence concerns the minimum over all rival finite realizations, not only the cost of the displayed machine. It is qualitative: no rate in $j$, quantitative robust radius, or optimality of the machine's own entropy is asserted.

\subsection{The reflected complete-visit certificate}
At a counted $B$ entrance with rate $r>0$, take $m$ complete $A$ visits and $m-1$ intervening $B$ visits on each outward flank. Apply the same outward selector $C$ to both; let $E$ be the intersection. Define the unnormalized Palm submeasure
$F_E(dt)=\PP_{\rm Palm}(E,B_0\in dt)$.
For stationary binary targets with $0<r<\infty$, finite strictly positive complete visits almost surely under crossing-Palm sampling, and selectors of zero Palm boundary mass, finite robust cost implies an exponential-mixture subprobability $H_E$ with
\begin{equation}\label{eq:overlap}
\begin{gathered}
H_E(dt)=\int_{(0,\infty)}\lambda e^{-\lambda t}\,\mu_E(d\lambda)\,dt
\le F_E(dt),\\
rD_0(F_E\Vert H_E)\le mV_{\rm rob},\\
D_0(F\Vert H)=\int\log(dF/dH)\,dF.
\end{gathered}
\end{equation}
If $F_E$ has positive mass then $H_E$ is nonzero. This is a necessary condition, not a sufficient realization theorem.

For completeness, in a finite lift let $\mathsf L$ be the full hidden $4m-1$-visit block law and $\mathsf L^R$ its reversal. With entrance row $u_*$ and pre-exit row $v_*$ in the outer color, stationary flow telescoping gives
\begin{equation}\label{eq:blockentropy}
\begin{aligned}
r\KL(\mathsf L\Vert\mathsf L^R)
&=2m\sigma_{A,\mathrm{act}}+(2m-1)\sigma_{B,\mathrm{act}}\\
&\quad +(2m-1)\sigma_X\\
&\quad +r[\KL(u_*\Vert v_*)+\KL(v_*\Vert u_*)]\\
&\le2m\sigma.
\end{aligned}
\end{equation}
The last endpoint term is at most $\sigma_X$ by log-sum. Both endpoints are required. Write $d\mathsf L^\#=\sqrt{d\mathsf L\,d\mathsf L^R}$ for the geometric overlap. Its restriction to $E$ projects to the central-duration density
\begin{equation}\label{eq:quadraticoverlap}
\begin{gathered}
h_E(t)=b_C^{\mathsf T}e^{tG_B}b_C,\\
(G_B)_{ii}=q_{ii},\qquad(G_B)_{ij}=\sqrt{q_{ij}q_{ji}}\quad(i\ne j).
\end{gathered}
\end{equation}
The full escape diagonal is retained. Symmetry gives nonnegative squared spectral weights; integrability discards nondecaying modes. For every measurable central-duration set $B_*$, the event $E\cap\{B_0\in B_*\}$ is invariant under block reversal because both outward selectors are the same. Its masses under $\mathsf L$ and $\mathsf L^R$ therefore agree, without requiring a globally reversible observed law for this certificate. The overlap satisfies $D_0(\mathsf L\Vert\mathsf L^\#)=\tfrac12\KL(\mathsf L\Vert\mathsf L^R)$. Project both measures to the accepted central duration and send rejections to one atom. Log-sum preserves the upper bound from \eqref{eq:blockentropy}. Cauchy--Schwarz and reversal invariance give domination on duration bins and on the rejected atom. Dropping its nonnegative contribution gives \eqref{eq:overlap}; retain the atom for \eqref{eq:robustbin}. Different flank selectors need not yield a square. The geometric-rate matrix with the original escape diagonal is established in Verley~\cite{verley2022}, Section~3, Eq.~(9); the selected-visit overlap use here is distinct.

An exponential mixture is decreasing. For equal-width bins $I$ before $J$, with zero target Palm mass on their boundaries and $x=F_E(I)<y=F_E(J)$, retain the rejected atom in the augmented overlap and coarsen to $J$ versus its complement. The overlap assigns $H_E(J)\le H_E(I)\le x$ to $J$. Adding the missing overlap mass only to the complement lowers the complementary log term, and $\db(y\Vert q)$ decreases for $q<y$. With zero cases by continuity, this gives
\begin{equation}\label{eq:robustbin}
\begin{aligned}
V_{\rm rob}&\ge\frac r m\db(y\Vert x),\\
\db(y\Vert x)&=y\log\frac yx+(1-y)\log\frac{1-y}{1-x}.
\end{aligned}
\end{equation}
The values are joint Palm masses, not probabilities renormalized after selecting $E$.

\subsection{Why the certificate survives local-\texorpdfstring{$J_1$}{J1} approximation}
Raw entrance rates and Palm laws need not converge along arbitrary fast hidden approximants. Instead fix $h>0$, apply the proxy \eqref{eq:proxy} to every approximant, and take its limit at that fixed mesh. Its entropy is no larger than the original. Its crossing-conditioned run vector is a function of the deterministic grid sequence; each run of length $n$ becomes an independent $\mathrm{Gamma}(n,h)$ duration under playback. Convergence of fixed grid cylinders at stationary c\`adl\`ag limits, followed by truncation to a sufficiently large finite grid word, gives convergence of the finite run vector in TV at this fixed $h$. The proxy entrance intensity is a two-frame probability divided by $h$; positive limiting intensity and the stationary Palm occupation bound control the run tails in this truncation.

Only on the target then let $h\downarrow0$ dyadically. Every true crossing and its finitely many neighboring marks are eventually resolved. The actual visible count on a unit interval is an integrable dominating variable, and a retimed run has variance $nh^2\to0$. Campbell's formula yields convergence of target crossing intensities and boundary-null marked probabilities. Taking these limits in the finite-bin inequality and using lower semicontinuity of binary KL proves \eqref{eq:robustbin} for the relaxation. For the full mixture statement, compactify duration and rate by $0$ and $\infty$. Rate zero produces a duration mass at infinity, and infinite rate a mass at zero; domination by the proper limiting Palm measure excludes both. Lower semicontinuity of $D_0$ completes \eqref{eq:overlap}; its finiteness prevents a nonzero selected measure from losing all overlap mass.

The clocks in Section~\ref{sec:upper}, at successive dyadic accuracies, have finite-dimensional Palm-tape TV convergence and the exact marginal properties. Thus \eqref{eq:finitemasses} follows using the same physical durations and parity decoding as in \eqref{eq:paritybins}. Every tier has $r=1/2$ and a finite-cost exact lift. Equation~\eqref{eq:robustbin} proves \eqref{eq:finitecosts}. Weighted initial coupling proves \eqref{eq:shortlimit}. The ideal target itself has $V_{\rm rob}(P)=\infty$ by $x=0<y$.

\subsection{Why finite short movies only converge}
Two finite hidden CTMCs with identical whole movies on a positive-length interval have identical global observed laws. For each label word, its cylinder probability is a finite product of label projections and $e^{s_iQ}$, hence is real analytic in all positive lag variables. Equality on the open simplex $\sum_i s_i<T$ extends to the connected positive orthant. All cylinders, and thus the c\`adl\`ag path laws, agree. Accordingly a nontelegraph finite tier cannot equal a telegraph on a whole positive-length interval; \eqref{eq:shortlimit} is convergence. The non-finite ideal target can agree exactly on its prescribed short window and differ later.

\section{Comparison, verification, and limitations}\label{sec:scope}
\subsection{Closest results and the claimed distinction}
The strongest comparison is with reversible binary inference, not with a visible-arrow estimator alone. Dobrynin and Stroujkova's Eq.~(7) and Supplement S5 give universal entropy bounds from persistence/short-return information, and S6 gives a finite compatible upper model~\cite{dobrynin2026}. For the present target and exact-nuisance finite tiers,
\begin{equation}\label{eq:persistences}
U_A(t)=U_B(t)=\tfrac12e^{-t}\qquad(t\ge0),
\end{equation}
by Palm inversion and the exponential marginals. Their one-color persistence input is consequently thermal here. The new claim is the specific combination of higher-order dependence, exact short-window camouflage, and the sharp tolerance-dependent price of a longer movie.

In the cited version~2, Aznagulov's Theorems~A--B concern stationary ergodic target laws and finite irreducible realizations: fixed hidden dimension gives closure and attainment when the exact cost is finite, and a positive state price gives an attained optimum when a finite-cost realization exists~\cite{aznagulov2026}. Theorem~D supplies an architecture-independent sojourn floor and retracts the earlier zero-infimum conjecture for its renewal benchmark. The exponential single-visit laws here pass that sojourn test. Our entropy envelope has neither a state price nor a fixed dimension, and the accuracy varies while the target remains fixed. Its asymptotic infimum order does not establish attainment.

Other comparison hypotheses also matter. Nitzan, Ghosal, and Bisker optimize observed transition and waiting-time constraints under a hypothesized network topology~\cite{nitzan2023}. Cheng, Bao, and Hou's observed time-arrow hierarchy is zero for a reversible visible law; its microscopic-recovery statement additionally requires pairwise distinguishable state readouts and conditional independence~\cite{cheng2026}, Eq.~(12) and Supplement~S4.4. A deterministic binary lumping with several hidden states per color lacks that distinguishability, so this recovery statement does not identify the hidden entropy in the present problem.

\begin{table*}[t]
\centering\small
\caption{Observation and optimization distinctions. Each comparison concerns the indicated result, not every result in the cited paper. Full access and version notes are supplied with the draft.}\label{tab:comparison}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Closest result & Inputs and conclusion & Distinction in this manuscript\\
\midrule
Skinner--Dunkel~\cite{skinner2021waiting} & Aggregated waiting laws or moments constrain entropy of compatible finite hidden models. & Both complete waiting laws are exactly exponential; information is in selected joint visits.\\
Dobrynin--Stroujkova~\cite{dobrynin2026} & A reversible four-state sensor family, universal lower bounds for compatible finite models, and a finite upper realization. & Prescribed low-order laws and a whole short movie are thermal; a longer fixed movie costs $\Theta(\eps^{-1})$ to approximate.\\
Pal--Reuveni--Rahav; Shiraishi~\cite{pal2021,shiraishi2021} & Transient first-passage uncertainty and optimized Fisher/pseudoentropy perturbations. & We bound a selected transient budget by stationary entropy with both boundaries, then remove unbounded peaks.\\
Pietzonka--Coghi; Prech et al.~\cite{pietzonka2024,prech2025} & Precision of counts/waits and long-time time estimation, with tight or saturating bounds in their settings. & Accuracy is finite-window path TV, at fixed physical time; the unconditional waiting variance stays thermal.\\
Aznagulov v2~\cite{aznagulov2026} & Exact-law optimization at fixed dimension or positive state price; uniform sojourn floor. & Unpriced, unrestricted finite-dimensional approximation and a separate whole-law robust relaxation; no optimizer assertion.\\
\bottomrule
\end{tabularx}
\end{table*}

The finite-order coding and correlated exponential realization ingredients also have predecessors~\cite{bradley2009,buchholz2021}. The packet's general prediction-space hierarchy overlaps an earlier internal lineage and is not a fresh claim of this paper. No exhaustive priority determination is asserted. Petkov~\cite[Theorem~4.1, Eqs.~(11)--(12)]{petkov2026} already obtains a finite-window dissipation bound from a completely positive matrix defect for matched past and future classifiers. Here the observable is a complete duration with identical outward selectors. We prove the sharp error law for a specified longer target window and a matching finite physical upper family. The original Horn-matrix branch and Petkov's stronger example that passes all matched-matrix CP tests are distinct and are deferred.

\subsection{Three meanings of minimum cost}
\begin{table}[tb]
\centering\small
\caption{The three optimizations are kept separate.}\label{tab:costscope}
\begin{tabularx}{\columnwidth}{@{}>{\raggedright\arraybackslash}p{0.23\columnwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Functional & Required agreement and conclusion\\
\midrule
$\cE_W(P,\eps)$ & Ideal target on a fixed long movie; $\Theta(\eps^{-1})$.\\
$\cE_{W,h}^{\rm grid}$ & Ideal target on deterministic frames, $h=c_{\rm grid}\eps^2$ sufficient; $\Theta(\eps^{-1})$.\\
$V_{\rm rob}(P_j)$ & Whole-law local-$J_1$ weak approximation to a fixed finite tier, then $j\to\infty$; qualitative divergence.\\
\bottomrule
\end{tabularx}
\end{table}
The constructed finite tier is a feasible upper model, not an identified optimizer. No formula links its robust minimum to its own approximation error with an optimal coefficient or exponent. Nor does a finite collection of event probabilities establish whole-law TV. The exact cancellations are existential and need not survive arbitrary perturbation of a small laboratory device. The bounded quantitative gate becomes rare as $m$ grows: already $(e^{-u}-e^{-v})^{2m}\le2^{-2m^2}$. No order-uniform sample efficiency is claimed.

\subsection{Scope of the supplied Lean evidence}\label{sec:formal}
The manuscript's analytic arguments are reconstructed from the complete retained science through Critic~2 after DRE5. Two separate supplied reference packets record checks of three existing endpoints under Lean~4.36.0 and Mathlib revision
\nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
They contain exact Challenge statements, repeated definitions, expression-readback results, source digests, and successful internal receipts. The compact packets reference, but do not contain, the native trees and compiled objects. The accepted C195 case supplies the matching native source trees; the Lean supervisor checked both closures against their exact source pins. No new Lean build, formalization, or independent proof-body replay was performed for this draft. The Challenge holes are intentional isolated problems; the recorded Solutions import separately checked native proofs.

\subsubsection*{CP30: uncapped inverse-TV infimum}
{\small\raggedright\noindent\nolinkurl{U12B145.original_uncapped_entropy_theta}\par}
Its native order parameter is $k\in\N$, corresponding to $m=k+1$ here, and its offset is $c$. Its exact hypotheses are
\begin{equation}\label{eq:nativehypotheses}
\begin{gathered}
c\ge\log(3/2),\quad0<u<v,\quad
v\le\mathrm{threshold}(2^{k+1},1),\\
0<z\le\mathrm{lo}(c).
\end{gathered}
\end{equation}
It uses the specific \texttt{idealFilm}, $L=(k+1)v+kz$, and
$W=2L+u+\mathrm{hi}(c)+\log2$.
The competitor law satisfies every stationary finite semigroup cylinder identity, and its deterministic observed restriction has the stated event-TV tolerance. The conclusion is a two-sided inverse-tolerance bound on the finite-cost infimum. Support reciprocity in its real-valued cost set identifies the finite part of \eqref{eq:sigma}; omitted one-way stationary flows have infinite extended cost. It is not a state or rate cap.

\subsubsection*{CP31: sufficient native grid}
{\small\raggedright\noindent\nolinkurl{U12B150.original_quadratic_grid_entropy_theta}\par}
It has the same target and hypotheses. Its copied mesh constant is literally
\begin{equation}\label{eq:nativemesh}
\begin{gathered}
T_{\rm native}=W-\tfrac12\log2=W',\\
\kappa=\left[(32+84W+8/(W-W'))(1+2\sqrt{W'})\right]^{-2},\\
h=\kappa\eps^2\le\min(1,u)
\end{gathered}
\end{equation}
for sufficiently small positive $\eps$. Its $T_{\rm native}$ is not the short camouflage horizon $T_0$. Substituting $g=64\eps$ into \eqref{eq:analyticmesh} gives the same displayed algebraic constant as \eqref{eq:nativemesh}. The Lean supervisor read the expanded target, window and grid definitions in the matching native sources.

\subsubsection*{B375: the same physical witnesses}
{\small\raggedright\noindent\nolinkurl{U12FiniteWitness.same_native_witness_telegraph}\par}
Its hypotheses are $k\in\N$ and $c\ge\log(3/2)$. It quantifies one sequence of actual calibrated finite machines and stationary regular path measures. Observed reversal is equality of the binary coordinate law under $t\mapsto-t$, with the c\`adl\`ag convention used here, not hidden-state reversal. The conjunction combines fixed-window telegraph-TV convergence for $0\le T\le\mathrm{lo}(c)$, finite exact cost, divergence of the all-finite-competitor robust minimum in the canonical local-$J_1$ Borel weak topology, and the two actual Palm-bin limits $0$ and $e^{-c}/16$. Its last conjunct also excludes, eventually, any common nonnegative product coefficient for the corresponding two unit-exponential bin probabilities. This rejects that specified product description using those same physical visits. It does not itself state the separate low-order marginal or limiting-ergodicity theorems, identify a robust rate, or prove optimality of its own cost.

B375 proves this conjunction for its specifically calibrated native \texttt{wordMachine} sequence. Section~\ref{sec:upper} supplies the analytic family used here; identity with that native implementation is not inferred from matching asymptotic orders or notation. The checked same-physical-witness claim is internal to B375; it is not an identification of its witness with the Section~\ref{sec:upper} generator.

The retained science associates $c=a$, $\mathrm{lo}(c)=c-\log(3/2)$, $\mathrm{hi}(c)=c+\log2$, and the threshold with $d_m$. The exact native sources support these translations, the complete-visit readout from actual durations, and the canonical whole-law local-$J_1$ definition. Stationarity translates the native window start $-L$ to the manuscript's $0$ without changing its length. The claim-to-proof map preserves the literal names and statements. Exact marginal preservation, the simultaneous kinetic bounds, the empirical certificate, and finite-window analyticity are presented here with analytic proofs, without assigning them a broader formal status from these three endpoints.

\subsection{Contributions and draft status}
Mark Gladden directed the research program, selected the scientific goals and model constraints, commissioned the iterative development and criticism, and is the named author responsible for subsequent review and publication decisions. AI systems made substantive contributions to the constructions, derivations, proof development, critical analysis, literature comparison, and manuscript preparation; separate AI-assisted Lean work supplied the scoped verification records. This draft does not imply that Mark personally derived or independently checked every proof. This private revision incorporates a second AI-assisted independent scientific reading, primary-source comparison, and static audit of supplied statements and receipts. The separate Lean supervisor has now checked the exact statement and definition comparisons. Further editorial review remains private. No external peer acceptance, experiment, new formal build, or public submission is claimed.

The scientific claim is therefore specific: for an explicit reversible target with thermal low-order observations, approximation on one longer fixed window has a sharp dissipation order, and a finite physical family retains a separate robust-cost separation. Optimal constants, minimal hidden dimension, necessary mesh resolution, and concentration from one dependent experimental record remain outside the established result.

\appendix
\section{All-competitor kinetic lower bounds}\label{app:kinetic}
These supporting bounds distinguish actual work from peak clock speed. They use the same bounded gate and target as the entropy theorem, but different changes of measure.

\subsection{Actual jumps}
At a crossing-Palm $B$ visit let $Z$ be any finite-valued mark of finitely many neighboring complete durations, independent of the central holding times conditional on the full embedded itinerary. A flank event satisfies this requirement. Denote the joint law of central duration and mark by $P_B$ and let $P_B^c$ multiply only that duration by $c>0$. If $r$ is the $B$ entrance rate and $K_B$ is internal $B$ activity,
\begin{equation}\label{eq:kineticdilation}
r\KL(P_B^c\Vert P_B)\le(K_B+r)\phi(c),\qquad
\phi(c)=c-1-\log c.
\end{equation}
Condition on the actual embedded itinerary of the finite marked block. The central visit has $N$ independent exponential holding times at their own escape rates; outside holds use independent clocks conditional on that itinerary. Scaling only these $N$ times has KL $N\phi(c)$. Data processing gives \eqref{eq:kineticdilation} because $r\E(N-1)\le K_B$. The added one is the genuine terminating crossing, not an idle uniformization tick. Infinite entropy does not affect this kinetic argument.

For $d=\eps/u$, choose $s=4d/\gamma$ and $c=b/(b+s)$. The late bin $J_s=(b,b+s]$ has competitor intensity $Y\ge3d$, while $cJ_s\subset I$ has intensity $X\le d$. Binary coarse-graining of \eqref{eq:kineticdilation} gives
\begin{equation}\label{eq:poissondivergence}
K\phi(c)\ge\dpois(Y\Vert X),\qquad
\dpois(y\Vert x)=y\log(y/x)-y+x.
\end{equation}
Indeed the omitted binary complement is another nonnegative intensity divergence. Using $\phi(b/(b+s))\le s^2/(2b^2)$,
\begin{equation}\label{eq:Klower}
K\ge\frac{b^2u\gamma^2(3\log3-2)}{8\eps}
\end{equation}
for sufficiently small $\eps$ that both bins fit. No observed reversal or exact marginal law is imposed on the competitor.

\subsection{Peak escape}
Uniformize a competitor at $\Lambda$ on stationary support. At a true visible crossing, conditional on the embedded itinerary including self ticks, its central duration is an Erlang law at common rate $\Lambda$, while flank holds use disjoint clocks. Thus the selected density has the nonnegative series
\begin{equation}\label{eq:nonnegseries}
f(t)=e^{-\Lambda t}\sum_{j\ge0}v_jt^j,\qquad v_j\ge0.
\end{equation}
For $q>1$, Cauchy--Schwarz on its coefficients gives
$f(t)^2\le e^{\Lambda t(q+q^{-1}-2)}f(t/q)f(qt)$.
Integrate over $(b,bq]$, use Cauchy again, and cancel the two change-of-variable Jacobians. For masses $X,Y,Z$ on $(b/q,b]$, $(b,bq]$, $(bq,bq^2]$,
\begin{equation}\label{eq:threebin}
Y^2\le e^{\Lambda b(q-1)^2}XZ.
\end{equation}
Put $s=16\eps/(u\gamma)$ and $q=1+s/b$. For small $\eps$, all bins fit, $q\le2$, and the target density on the positive interval lies between $\gamma$ and $2\gamma$. With $d=\eps/u$ one obtains $X\le d$, $Y\ge15d$, and $Z\le65d$. Therefore
\begin{equation}\label{eq:Lambdalower}
\Lambda\ge\frac{b(u\gamma)^2\log(45/13)}{256\eps^2}.
\end{equation}
Uniformization ticks prove the peak statement but cannot replace the actual-jump accounting in \eqref{eq:kineticdilation}. Equations~\eqref{eq:Klower} and \eqref{eq:Lambdalower}, together with Section~\ref{sec:upper}, complete the kinetic parts of Theorem~\ref{thm:main}.

\section{An independent-record certificate}\label{app:statistics}
The population inequality \eqref{eq:gridcertificate} can be used with finite data under an explicit sampling design. Fix the gate, $s,h$, and $g=u\gamma s$ before examining data. Take $N$ independent stationary grid windows and one independent playback clock for each. Let $A_N,B_N$ count early and late successes. The two counts within a window can be dependent; across windows each has a binomial marginal.

Declare a certificate when
\begin{equation}\label{eq:testrule}
A_N/N\le g/16,\qquad B_N/N\ge3g/4.
\end{equation}
If either true early probability exceeds $g/8$ or true late probability is below $g/2$, a Chernoff bound and a union bound give pass probability at most $2e^{-Ng/64}$. Thus except with that false-certification probability, a passing result allows $x\le g/8$, $y\ge g/2$ in Proposition~\ref{prop:gridcertificate}. For a model tolerance $\tau\le g/32$ and $q_h\le g/32$, use $X\le3g/16$ and $Y\ge15g/32$.

Conversely if $x\le g/32$ and $y\ge7g/8$, failure probability is at most $2e^{-Ng/112}$. Hence
\begin{equation}\label{eq:samples}
N=\left\lceil\frac{112\log(2/\alpha)}g\right\rceil
\end{equation}
suffices for size at most $\alpha$ and power at least $1-\alpha$ under the respective hypotheses. The target and sufficiently close grid laws satisfy the power assumptions with \eqref{eq:analyticmesh}. One can instead insert simultaneous one-sided binomial intervals into \eqref{eq:gridcertificate}.

For the illustrative design $m=1$, $T_0=0.4$, $a=\log4$, $u=\log(4/3)$, $v=w=\log2$, $z=0.4$, one has $\theta=1/16$, $\gamma=1/512$, and $W=\log(256/3)\simeq4.446565$. Taking $s=10^{-6}$ and $\alpha=0.05$ gives approximately $7.35\times10^{11}$ independent windows and the conservative mesh $h\simeq1.65\times10^{-29}$ in the chosen time units. These sufficient constants describe no actual experiment and no practical detector. Repeated playback of one record does not create independent windows. Unknown mixing, missed visits, or timing jitter require a separate observation model. Passing these two tests does not estimate global TV, and no sample-optimality claim is made.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}